\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb,mathtools,bm,mathrsfs}
\usepackage{booktabs,array,longtable,tabularx,enumitem,graphicx,tikz,xcolor}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[letterpaper,textwidth=5.76in,textheight=8.36in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\definecolor{mrink}{HTML}{173A48}
\usepackage[colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Sym}{Sym}

\newcommand{\calU}{\mathcal U}
\newcommand{\calT}{\mathcal T}

\newtheorem*{principal}{Main theorem}

\hypersetup{pdfauthor={Kevin Cui},pdftitle={A single triangle tests field representability through ordinary symmetric powers},pdflang={en-US}}
\begin{document}
\begin{center}
{\LARGE\bfseries A single triangle tests field representability\\[3pt] through ordinary symmetric powers\par}
\medskip
{\large\href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui}\par}
\smallskip
{\small 31 December 2026\par}
\end{center}
\begin{abstract}
A finite matroid is representable over a commutative field if and only if some full tensor product with the three-point line admits ordinary full-rank symmetric powers in every degree. The criterion applies to disconnected matroids and allows the product to be chosen separately at each degree. We extract graphic products from a restricted part of the ordinary square and use the resulting division-ring coordinates to recover commutative coordinates. As a separate result, a complete quadrangle in a matroid forces products with arbitrarily large complete graphs as minors of sufficiently high ordinary powers.
\end{abstract}
\noindent\textit{Keywords.} matroid representability, ordinary symmetric powers, tensor products, division rings.
\par\noindent\textit{2020 Mathematics Subject Classification.} 05B35.

\section{The field test}
Write $\Delta=U_{2,3}$, and let $\calT(M,N)$ consist of matroids on
$E(M)\times E(N)$ whose ranks on rectangles are products of the two ranks.
Write $\calU$ for the class admitting full-rank ordinary symmetric powers
in unbounded degrees, with the labelled slices of \cite[Definition 2.12]{And}.
\begin{principal}
For a finite matroid $M$,
\[
 M\text{ is representable over a field}\quad\Longleftrightarrow\quad
 \calT(M,\Delta)\cap\calU\ne\varnothing .
\]
\end{principal}
The auxiliary factor in \cite[Theorem D]{S05} was the cycle matroid
of two triangles sharing an edge. We reduce that test to one triangle.
By \cite[Theorems~A and~B]{CuiRank}, without an auxiliary factor the
condition $M\in\calU$ characterizes field representability in rank at
most three but fails in every rank at least four; thus the single
triangle factor $\Delta$ cannot be omitted in general.
The condition concerns the powers of a product, so no closure of
$\calU$ under adjoining a triangle is presumed.

Here is the role of the two parts of the proof. Section~\ref{A2:chapter}
builds complete-graph minors when a quadrangle is present. Its construction
allows the same graph to be drawn in many independent arrays while
preserving the matroid on each edge. Section~\ref{A2:singlechapter}
uses those operations on a different family of arrays. It does not
assume that the input matroid contains a quadrangle. Two copies of each
basis index first provide two sets of coordinates. Carefully chosen
additional labels then force the required agreement between them.

\section[One quadrangle and a graphic test]{A graphic test in the ordinary powers of a single quadrangle}
\label{A2:chapter}

\newcommand{\Atcone}[1]{#1^{+}}
\newcommand{\Atgrid}{\mathcal R}
\newcommand{\AtC}{\mathcal C}
\newcommand{\AtM}{\mathcal M}
\newcommand{\AtQ}{\mathcal Q}

\subsection{The result and its scope}

Write $\Delta=U_{2,3}$, and $G_s=M(K_{s+1})$ for the cycle
matroid of the complete graph on $s+1$ vertices. A tensor
product of $M,N$ is a matroid on $E(M)\times E(N)$ with rank
$r_M(X)r_N(Y)$ on every box $X\times Y$. A complete quadrangle
in this paper means a labelled $G_3$ restriction, consisting
of the six edges of a tetrahedron.

\begin{theorem}[One complete quadrangle]\label{A2:main}
Let $M$ be a loopless finite matroid containing a complete
quadrangle. For $s\ge2$ put
\[
                   m=8(s^2+2s+4).
\]
Every ordinary symmetric power of $M$ of degree $2m+1$ has
a minor that is a tensor product of $M$ and $G_s$.
Consequently, if $M$ is connected and has ordinary powers
in unbounded degrees, then $M$ is representable over a
division ring.
\end{theorem}

We follow N.~Anderson (2024),
Definition~2.12 of
\href{https://arxiv.org/abs/2306.14771v3}{arXiv:2306.14771v3}.
An ordinary power through degree $d$ is a sequence
of matroids $Q_j$ on the words of length $j$ in $E(M)$ with
commuting letters and repetitions allowed, for $1\le j\le d$.
Here $Q_1=M$, and multiplication by any fixed loop-free word of length
$d-j$ identifies $Q_j$ with its restriction in $Q_d$.
Words involving loops are loops. The rank of $Q_d$ is $\binom{r(M)+d-1}{d}$. All intermediate
multiplication rules follow on multiplying through to degree $d$
with one common extra word. For every basis $B$ of $M$, its words
in degree $d$ span by substitution of one letter at a time.
Their number is the prescribed rank, so they form a basis. The
same assertion in lower degree follows by multiplying by a word
on $B$. Loops can be removed before applying the theorem and
restored as loops for the representation conclusion.

For the final implication we use K.~Cui (2026),
\emph{Tensor products, symmetric squares, and matroid
representability}, S05, Theorem A(i),
\href{https://hexagonmath.org/abs/2612.10510v1}{Hexagon 2612.10510v1}.
Division rings here can be noncommutative and vectors are columns
in right vector spaces. This implication leaves a commutativity
problem. The minor construction itself uses no representation
and applies to the given ordinary power.

A quadrangle supplies a triangle on three products in degree
two. Its ordinary powers give a sequence of copies of $M$ with
consecutive copies joined element by element. The task is to
identify far-apart copies while preserving all the incidences
needed on a graph. For that purpose we use the parts of the
ambient power outside the triangle of products. Each basis
element has its own two-dimensional array there. A local
contraction in each array lets two paths cross. Its proof has
to retain all the circuit relations of the underlying graph.
Endpoint parallelism alone would not establish that conclusion.

\subsection{Arrays with a common vertex}

For self-containedness, Lemmas~\ref{A2:array} and~\ref{A2:cross} below
reproduce the graphic-array and crossing lemmas from
\cite[Lemmas~7.2 and~7.3]{CuiRank}.

For a finite simple graph $L$ let $\Atcone L$ mean the graph
obtained by adding an apex $o$ and every edge from $o$ to a
vertex of $L$. Call the latter edges spokes. In an array the
label $p_v$ is the spoke at $v$, and $q_{vw}$ is the edge
between neighboring vertices $v,w$. A cell of a square lattice
has a further point $z$ satisfying the following rule. Its two
horizontal edges together with $z$ form a triangle, and so do
its two vertical edges together with $z$.

\begin{lemma}[Graphic arrays]\label{A2:array}
Suppose the spokes of a rectangle of lattice vertices are
independent, every neighbor edge forms a triangle with the two
corresponding spokes, and each unit cell has a point satisfying
the stated rule. Then the spokes and the neighbor edges carry
the cycle matroid of the graph with apex. The conclusion holds
also for a right triangular array cut from the rectangle by a
lattice diagonal, using the cells entirely contained in it.
\end{lemma}
\begin{proof}
Every tree spanning the graph with apex spans all spokes by
propagation along its edges. Hence forests are independent.
A unit cell has edge rank at most three by submodularity on
the two lines through $z$. Its four edges are therefore a
circuit. In a rectangle all horizontal edges and the leftmost
vertical column span the other vertical edges by these circuits.
The same argument works for a right triangle, after reflecting
the coordinates so the rows start on the left. This gives
rank at most the number of lattice vertices minus one on the
neighbor edges.

Any spanning tree on the lattice vertices now spans the neighbor
edges. Given a cycle avoiding the apex, extend the path obtained
by removing one edge to such a tree. Each extra edge enters
a new vertex and adds rank even in the presence of the removed
edge. Indeed its spoke triangle and independence of the spokes
put it outside the span of all earlier vertices. Subtracting
these increments proves dependence of the cycle. For a cycle
through the apex the dependence follows by propagating a
spoke around its path. This proves the graphic assertion.
\end{proof}

We will also use a boundary of diagonal steps. If a diagonal
edge is in a triangle with its two spokes and in another triangle
with the two edges of a length-two lattice path between its
endpoints, then it is the required graphic diagonal. More
precisely, if all these diagonals have such triangles, the old
tree on the lattice vertices still spans all nonspoke edges.
The proof of Lemma~\ref{A2:array} applies to the enlarged graph,
since each entering edge still adds rank over the old spokes.

\subsection{A crossing inside four cells}

We state a local lemma in an arbitrary graph with apex, so that
the lemma can be repeated after previous contractions. In a
$3$ by $3$ square of lattice vertices denote the center by $v$
and the four neighbors in cyclic order by $a,b,c,d$. Denote the
four corner vertices by $w_{ab},w_{bc},w_{cd},w_{da}$ and the
four cell points by $z_{ab},z_{bc},z_{cd},z_{da}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.32cm,y=1.05cm]
\draw[mrink,thick] (-1,-1) grid[xstep=1.32cm,ystep=1.05cm] (1,1);
\foreach \x/\y/\n in {0/0/v,1/0/a,0/1/b,-1/0/c,0/-1/d}{
\fill[mrink] (\x,\y) circle(2pt);
\node[above right] at (\x,\y) {$\n$};}
\foreach \x/\y/\n in {1/1/ab,-1/1/bc,-1/-1/cd,1/-1/da}{
\draw[thick] (\x-.07,\y-.07)--(\x+.07,\y+.07)
  (\x+.07,\y-.07)--(\x-.07,\y+.07);
\fill[orange!80!black] (.5*\x,.5*\y) circle(2.4pt);
\node[below] at (.5*\x,.5*\y) {\small$z_{\n}$};}
\draw[->,thick] (1.45,0)--(2.35,0);
\draw[mrink,very thick] (2.8,0)--(4.8,0);
\draw[white,line width=6pt] (3.8,-.4)--(3.8,.4);
\draw[orange!80!black,very thick] (3.8,-1)--(3.8,1);
\node[right] at (4.8,0) {$a$};
\node[left] at (2.8,0) {$c$};
\node[above] at (3.8,1) {$b$};
\node[below] at (3.8,-1) {$d$};
\end{tikzpicture}
\caption{Contract the four corner spokes and the four cell points.
The remaining graph identifies opposite ports in pairs, with
the two pairs separate.}
\label{A2:crossfig}
\end{figure}

\begin{lemma}[Crossing]\label{A2:cross}
Suppose an ambient matroid has a graphic restriction consisting
of the edges of a graph with apex, including the spokes at
all its vertices and all edges of the indicated square.
Suppose the four additional cell points satisfy the cell rule.
Contract the four corner spokes and all four cell points. On
the spokes and graph edges not incident with $v$ or a corner
vertex the result is exactly the graphic matroid obtained by
identifying $a$ with $c$ and $b$ with $d$. Loops and duplicate
edges in this description are allowed.
\end{lemma}

\begin{proof}
Write $O$ for the four corner spokes and $Z$ for the four
cell points. We first prove
\begin{equation}\label{A2:zrank}
          r(Z\mid O)=3,\qquad
          \text{any three points of $Z$ span $Z$ modulo $O$}.
\end{equation}
In the contraction by $Z$, opposite horizontal edges in each
cell are parallel or both loops, and the same holds for vertical
edges. Thus the two corresponding horizontal steps of the top
and bottom sides agree up to parallelism. The four corner
spokes have rank at most three in this contraction. To see this,
index the vertices $(i,j)$ with $0\le i,j\le2$. Starting
from the three corners $(0,0),(2,0),(0,2)$ add the temporary
spoke at $(1,0)$. The two horizontal steps on the bottom
row are now spanned. Use the top row to obtain the remaining
corner. The temporary spoke is independent over the four corners
modulo $Z$, since contracting all vertical edges kills $Z$ and
leaves three distinct independent column spokes. Exchange removes
the temporary spoke. This gives $r(O\cup Z)\le7$.

After contracting $O$, abbreviate each vertex name to its spoke
and write $e_i$ for edge $vi$ at a port $i$. Then
\begin{equation}\label{A2:two}
          z_{ij}\in\cl\{e_i,j\}\cap\cl\{e_j,i\}
                    \qquad(ij=ab,bc,cd,da).
\end{equation}
Each of the two relations is a triangle. Before the corner
contraction the corresponding opposite pair of edges is skew
to $O$, as those two edges and $O$ are a forest. The surviving
outer edge is now parallel to the appropriate spoke. Any three
cyclically consecutive cell points are independent. The first
is a nonloop, the next introduces a fresh port and the last
introduces the fourth port. Each introduction is independent
over the earlier spokes and $v$ by its triangle with the fresh
port and an old edge. This proves \eqref{A2:zrank}.

In the contraction by $O\cup Z$, relation~\eqref{A2:two}
identifies $a,c$ with $e_b$ up to parallelism and similarly
identifies $b,d$ with $e_a$. The center spoke is spanned by
$a,b$. If there were $n$ nonapex vertices initially, the
contraction removes seven ranks from their span. The retained
spokes after the two identifications have at most $n-7$ distinct
points and span that entire remaining space. Consequently the
distinct retained spokes are independent and the stated
parallelisms are nonzero.

It remains to verify graph circuits. Work after contracting
$O$, so the external graph still has its original graphic
ranks. Let $F$ be the edges of a simple cycle after the two
identifications, including a possible loop or two-edge cycle.
If $F$ was already dependent, there is nothing to show. Otherwise
it is a forest before the identifications, and we will prove
\begin{equation}\label{A2:loss}
                           r(Z\mid F)\le2.
\end{equation}
This gives the required loss of at least one in $F$ by
\eqref{A2:zrank}.

Split the two identified vertices on the cycle into their
original ports. Say a vertex splits the traversal if its two
incident ends on the cycle use different ports. At least one
does so, as $F$ was a forest. If exactly one does, say the
$a,c$ vertex, the result is a path from $a$ to $c$. At least
one of $b,d$, say $b$, is not on this path. In the graphic
quotient by $F$, $a,c$ represent the same vertex $X$ and $b$
a different vertex $Y$. If both identified vertices split the
traversal, the result consists of two paths, one connecting
$a$ to one of $b,d$ and the other connecting $c$ to the other
port. These paths are disjoint. Denote their two quotient
vertices by $X,Y$. In either case there are two different
cells whose unordered port pairs become the very same
$\{X,Y\}$. For the first case take $ab,bc$. For the second
take the two cells with ends in different components.

In this quotient the center $v$ is still an isolated vertex
with respect to $F$. If neither $X$ nor $Y$ is the apex, then
$v,X,Y$ are independent spokes. The two lines
$\cl\{e_X,Y\}$ and $\cl\{e_Y,X\}$ together have rank three
by the graphic restriction. Their intersection has rank at
most one. Here $e_X,e_Y$ denote the respective edges to $v$,
with duplicates parallel. If one of $X,Y$ is the apex,
one of the two spans already has rank at most one. By
\eqref{A2:two} the two indicated cell labels therefore have
joint rank at most one. Any three of $Z$ spanned the four
before the further contraction by $F$, so choosing a triple
containing this pair proves \eqref{A2:loss}.

Finally, every nonloop edge between distinct retained vertices
still gives its spoke triangle. The closure relations persist,
and the two spokes are independent. Every spanning tree of the
resulting graph with apex spans all spokes, by propagation.
All forests are independent and all graph cycles have just
been proved dependent, as required.
\end{proof}

A family of such crossings on vertex-disjoint squares may be
implemented one at a time. A later square retains the independent
spokes at its nine vertices, and the entire restriction spanned
by them keeps all its ranks, since loss of rank under contraction
is nondecreasing with the subset. In particular the cell rule
persists there. The proof of \eqref{A2:loss} is needed even when
both signals at a crossing have other occurrences in the same
large construction.

\subsection{Identifying copies along a path}

Here is an abstract observation used to convert a long path
to a product with an arbitrary graph. Fix a basis $B$ of a
loopless rank-$r$ matroid $M$. Suppose a matroid contains
labels
\[
         p_i(x)\quad(0\le i\le m),\qquad
         q_i(x)\quad(0\le i<m),\qquad x\in E(M).
\]
Assume the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each fixed index the $p_i$-labels and the $q_i$-labels
give copies of $M$. All $p_i$-copies form a direct sum.
\item For all $i,x$ the three labels $p_i(x),p_{i+1}(x),q_i(x)$
form a triangle.
\item For each $b\in B$ the sequence $p_i(b),q_i(b)$ occurs
in a graphic restriction with apex. Its $p_i(b)$ are the
spokes at distinct path vertices $0,\ldots,m$, and $q_i(b)$
the corresponding path edges. The graphic restrictions for
the different $b$ are skew in the joint sense that their
union has rank the sum of their ranks.
\end{enumerate}
The vertices other than path vertices will be used for
identifications.

\begin{lemma}[Path identification]\label{A2:fold}
Let $\pi$ be a partition of the path vertices. In each of the
graphic restrictions assume there are disjoint trees, one for
each nonsingleton class, joining precisely its path vertices
and avoiding the apex. The trees use no path edges and all the joined path vertices
are leaves of their respective trees.
Contract the edges of these trees in all $r$ restrictions.
On the path copies the result, after keeping one spoke copy
per class, is a tensor product of $M$ with the cycle matroid
of the path with the indicated identifications and an apex
joined to every class. Path loops may be discarded.
\end{lemma}

\begin{proof}
For the basis labels the assertion follows from the graphic
contractions and the direct sum. In particular the remaining
spoke bases, one per class, have their full total rank and
every individual spoke copy has been preserved.

We first show that the identified spoke copies agree point
by point up to parallelism. Compare two occurrences $i<j$ of one class. In each of the
$r$ restrictions their connecting tree path has no other
path vertex in its interior by the leaf assumption.

Contract just these $r$ connecting paths. In each basis
restriction the interval of path edges from $i$ to $j$ closes
to a cycle, with the common spoke at its ends. Thus the
set
\[
                D=\{q_t(b):i\le t<j,\ b\in B\}
\]
has rank $r(j-i-1)$ and is skew to the $i$-spoke copy.
It is skew to the $j$-spoke copy as well. After contracting
$D$, all $q_t(x)$ on the interval are loops, by (a).
Now (b) shows that the two end labels for $x$ agree up to
parallelism, and neither was lost. As $D$ was skew to the
union of the two end copies, they already agreed before
contracting $D$. This agreement persists upon contracting
the rest of the trees.

We verify the rows of the product. A path edge whose ends
are in different classes retains its copy of $M$ since its
basis labels are still independent. For one $x$, all forest
edge sets in the graph with apex are independent by propagation
of its spoke triangles. A cycle through the apex is dependent
by the same triangles. For a cycle $J$ avoiding the apex,
let $S$ consist of its spoke labels for $x$ and let $D_J$
consist of its edge labels for the entire basis $B$. All the
$x$-edges of $J$ lie in both closures. But after contracting
$D_J$ at least one spoke in $S$ survives. Indeed the basis
spokes at any one vertex still have rank $r$ by the separate
graphic contractions, and hence the entire spoke copy retains
its ranks. Therefore
\[
       r\big(\cl S\cap\cl D_J\big)
       \le r(S)-r(S\mid D_J)\le |J|-1.
\]
The loop case follows directly from the basis rows, and
parallel graph edges are covered by the same argument on a
two-edge cycle. Thus each row is graphic. The spoke rank is
the required total rank because the triangles span all edge
labels. Products of bases span by substitution in the two
directions, hence are bases by their size. Extending bases
of subsets to bases of the two factors gives the box ranks.
\end{proof}

\subsection{The six labels}

For a complete quadrangle use the notation
\[
                    a,\ b,\ c,\ a',\ b',\ e .
\]
Here $a,b,c$ are a basis of the restriction, and the four
triangles are
\[
              aca',\quad bcb',\quad abe,\quad a'b'e .
\]
In the standard representation one could write
$a'=a-c$, $b'=b-c$, $e=a-b$. The proof below uses only
the listed circuits.

\begin{lemma}[Opposite products]\label{A2:opposite}
In every ordinary square of the quadrangle the labels
$ab',a'b,ce$ form a triangle.
\end{lemma}
\begin{proof}
This is the opposite-pair observation of S05, in the proof
of the non-Desargues obstruction. Here is a rank verification.
All three products lie in the span of $ab,ac,bc$ and also
in the span of all pairs containing a letter of the line
$a'b'e$. In the six-dimensional square of the restriction
the latter has rank five by a word basis beginning with a
basis of the line. The first span has rank three, and $ab$
is outside the second. Indeed after contracting all multiples
of the line its two letters remain nonloops and parallel, so
$ab$ is parallel to the surviving square of a basis point off
the line. Equivalently one can substitute that point and the
line basis in each of the two slots. Submodularity bounds
the common rank by two. Each product is a nonendpoint point
on a distinct side of the triangle on $ab,ac,bc$, so no two
are parallel.
\end{proof}

In degree $2m+1$ write
\begin{align*}
 T_{ij}&=a^{m-i}(a')^i b^{m-j}(b')^j\qquad (0\le i,j\le m),\\
 S_{ij}&=T_{ij}/(ab)\qquad(0\le i,j<m).
\end{align*}
On the antidiagonal $i+j=m$ and its immediate predecessor
take
\begin{equation}\label{A2:path}
      p_i(x)=T_{i,m-i}x,\qquad
      q_i(x)=S_{i,m-1-i}\,cex .
\end{equation}
They form copies of $M$ for fixed indices. The consecutive
triangles (b) follow from Lemma~\ref{A2:opposite}. To obtain
(a) and (c) we use more of the same ordinary power.

\subsection{Independent arrays for the basis}

Extend $a,b,c$ to a basis $B$ of $M$ and write
$B_0=B\setminus\{a,b,c\}$. In the ordinary power of degree
$2m+1$ consider these sets of labels:
\[
\begin{array}{ll}
 \AtC: & C_{ij}=c T_{ij},\\
 \mathcal A: & a^{m+1}\Sym^m\{a,b,b'\},\\
 \mathcal B: & b^{m+1}\Sym^m\{b,a,a'\},\\
 \mathcal D_d: & d T_{ij}\quad(d\in B_0).
\end{array}
\]
Each index pair ranges over the entire square $0\le i,j\le m$.
All these labels together are independent. For $\AtC$ one
may replace $a'$ and $b'$ by $c$ in the spanning calculation,
using the two pencil triangles separately and in both directions.
The result is the set of words
\[
                 a^u b^v c^{2m+1-u-v},\qquad
                         0\le u,v\le m.
\]
For $\mathcal A,\mathcal B$ make the same change. These sets
then give respectively the parts of the three-letter word basis
with $a$-exponent at least $m+1$ and with $b$-exponent at least
$m+1$. These are disjoint and together with the preceding
square exhaust that word basis. For each $d$ one obtains the
analogous square times $d$, disjoint from all the previous
parts. The changes preserve the number of labels and their
joint span. This proves independence, as well as joint skewness
of their closures.

Contract the set
\begin{equation}\label{A2:cut}
                  F_0=\{C_{ij}:i+j<m\}.
\end{equation}
The remaining portions of the arrays are still independent.
We describe the graphs carried in their spans. Each elementary
horizontal or vertical step below replaces one letter by
another on a specified three-point line. The edge label is
the third letter times the common multiplier. When the two
steps in a cell use separate factors, the common multiplier
of the four corners times the two third letters supplies its
cell point. The required two triangles are multiplication
images of the original ones.

\paragraph{The $c$-array.}
The vertices $C_{ij}$ with $i+j\ge m$ have horizontal and
vertical edges using $aca'$ and $bcb'$, respectively.
The initial triangular portion is unaffected by the contraction
because it is spanned by the surviving basis part. Each boundary
step from $(i+1,j)$ to $(i,j+1)$, $i+j=m-1$, has the diagonal
edge $q_i(c)=c^2eS_{ij}$. It forms a triangle with the two
spokes by \eqref{A2:path}. The two edges through the upper
corner $(i+1,j+1)$ have labels $c^2a'S_{ij}$ and
$c^2b'S_{ij}$. Thus the diagonal also forms a triangle with
these edges by $a'b'e$. The array with boundary diagonals is
graphic by Lemma~\ref{A2:array}.

\paragraph{An extra basis letter.}
The square $\mathcal D_d$ has the same horizontal and vertical
steps with common multiplier $d$ in place of $c$. Use its
upper triangular part. The identical triangle on $a',b',e$
certifies the boundary edge $q_i(d)=dce S_{ij}$. All these
points lie in the closure of $\mathcal D_d$, so its graphic
assertion is unaffected by \eqref{A2:cut}.

\paragraph{The $a$-array.}
Use the triangular coordinates
\[
           A_{u,j}=a^{m+1}a^u b^{m-u-j}(b')^j,
                    \qquad u,j\ge0,\quad u+j\le m .
\]
Horizontal moves in $j$ have edge letter $c$, vertical moves
in $u$ have edge letter $e$. A full cell has the two required
$b$ factors before the two steps, giving the cell point with
letters $ce$. Thus the whole array is graphic. We show that
the desired $a$-path coincides, up to parallelism, with its
boundary $u=0$ in reverse order.

For $i+j=m$, the term $T_{ij}a$ is parallel after contraction
to $T_{0j}a=A_{0,j}$. Indeed in decreasing $i$ the successive
third terms are $C_{i-1,j}$, all killed by \eqref{A2:cut}.
For $i+j=m-1$ put $H_{ij}=a^2 c S_{ij}$. The edge
$q_i(a)=ace S_{ij}$ is parallel to $H_{ij}$ because their
third term on $abe$ is $abc S_{ij}=C_{ij}$. For $t=1,\ldots,i$,
the third term between $H_{tj}$ and $H_{t-1,j}$ is
\[
                  c^2 a^{m-t+1}(a')^{t-1}
                          b^{m-j-1}(b')^j .
\]
This is spanned by $C_{t-1,j},C_{t-1,j+1}$ by the $bcb'$
relation. Both are killed. Thus $q_i(a)$ is parallel to
$H_{0j}$, precisely the edge between $A_{0,j}$ and
$A_{0,j+1}$. All the claimed parallelisms are nonzero since
the final representatives are nonloops in the unaffected
array.

\paragraph{The $b$-array.}
Interchanging $a,b$ and $i,j$ gives the triangular coordinates
\[
           B_{u,i}=b^{m+1}b^u a^{m-u-i}(a')^i
                   \qquad(u+i\le m),
\]
with the $b$-path running in increasing order on $u=0$.
The successive reductions use $C_{i,j-1}$, and the edge
calculation starts from $b^2 c S_{ij}$.

The paths for the different basis letters now lie in the
closures of separate surviving arrays. In particular all their
spoke bases together have rank $(m+1)r$ after the contraction.
The full $p_i$-copies have this joint rank and all their ranks
are unchanged, since each was already spanned by its basis.
For the $q_i$-copies the same argument applies separately at
each $i$, using the $r$ independent boundary edges in the
different arrays. The triangles on each $x$ in \eqref{A2:path}
survive because their two spokes are independent. This proves
all three requirements of the path construction.

\subsection{The layout and the proof}

We give the placements explicitly. Choose a walk
$w_0,\ldots,w_L$ on $s$ vertices that covers all edges of
$K_s$ and never stays at one vertex for a step. One can take
$L=s(s-1)$ by traversing an Euler circuit of the graph in
which every edge occurs twice. Number the vertices
$1,\ldots,s$ and put
\[
       t_j=8(s+2+j)\qquad(0\le j\le L).
\]
In a path of length $m$ identify two selected positions $t_j$
when their walk vertices agree. All other positions have
singleton classes. We implement this partition in each graphic
restriction.

In each of the two arrays with horizontal boundary, use a
vertical segment at every selected column for a repeated
walk vertex $h$, going from the boundary to height $8h$.
For that $h$ put a horizontal segment at that height between
its leftmost and rightmost selected columns. For a reversed
boundary sequence the selected columns are $m-t_j$.
All selected columns are between $8(s+2)$ and $m-8(s+2)$,
so the segments lie inside the triangle, with room at the
upper boundary. Ignore singleton occurrences.

For the triangular arrays $i+j\ge m$, place vertical segments
at $i=t_j$ from the path vertex $(t_j,m-t_j)$ upwards to
height
\[
                    y_h=m-8(s+1)+8h.
\]
Again join the positions of a repeated vertex by one
horizontal segment at that height. The least possible height
is $m-8s$, at least sixteen steps above the highest start.
The largest is $m-8$. Every horizontal segment lies entirely
in the upper triangle.

In either layout a crossing of different trees occurs in the
interior of both segments. The horizontal levels are separated
by at least eight and so are the vertical columns. At every
crossing put the square of Lemma~\ref{A2:cross}, centered at
the crossing. Its nine vertices lie inside the array and avoid
the path boundary. All these squares are vertex-disjoint. Its
four corners lie on neither segment and no other segment passes
through them. On each of the two segments replace its two
steps through the center by the identification of its opposite
ports. Lemma~\ref{A2:cross} implements precisely these
identifications on the retained graphic restriction. No step
is removed at a meeting of segments of the same tree. At the
end the desired trees are disjoint, and every selected path
vertex is a leaf.

\begin{proof}[Proof of Theorem~\ref{A2:main}]
Use the path \eqref{A2:path} and contraction \eqref{A2:cut}
above. Apply the crossing contractions in the separate
arrays. The boundary spokes remain independent in each graphic
restriction and still jointly independent by skewness of the
arrays. Consequently the entire matroid spanned by the path
spokes, including all the nonbasis copies and path-edge labels,
retains all its ranks. If a path label has been exhibited only
up to parallelism with a graphic representative, keep the
specified label. This does not change the argument.

Contract the trees in the layout and apply
Lemma~\ref{A2:fold}. We obtain a product with the graph of the
identified path and its apex. On the graphic side, discard
the two unused ends of the path and the spokes at the
unselected positions. Suppress the internal vertices of each
walk segment by contracting all but one of its path edges.
Delete duplicate edges, keeping one for every edge of $K_s$,
and keep the apex spokes at the $s$ classes. This gives $G_s$.

For clarity the graphic operations yield minors of the full
product. Deleting an edge deletes its whole column. For a
contraction set $F$ in a factor $N$, contract $E(M)\times F$.
For a box $X\times Y$, extend a basis of $X$ in $M$ to a basis
of all of $M$. The rows on this basis have additive ranks by
the box formula, and the full set of rows over $F$ is spanned
by these rows. The rank of the contracted set together with
the box is
\[
       (r(M)-r_M(X))r_N(F)+r_M(X)r_N(F\cup Y).
\]
Subtracting $r(M)r_N(F)$ proves exactly the required rank for
a product with $N/F$. This proves the finite assertion.
Truncate the given unbounded powers to the required degrees
and invoke the graphic test of S05 for connected $M$.
\end{proof}

\section[A single triangle suffices]{One triangle as a fixed test for field representability}
\label{A2:singlechapter}

\subsection{The assertion}

Let $\mathcal U$ denote the class of finite matroids with
ordinary symmetric powers in every degree. We write
$\mathcal T(M,N)$ for the set of full tensor products of $M$
with $N$. In S05, Theorem D, the fixed auxiliary matroid in
one of the field criteria is the diamond, consisting of two
triangles on a common point.

\begin{theorem}[Single triangle]\label{A2:single}
For every finite matroid $M$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ is representable over a commutative field.
\item Some $A\in\mathcal T(M,\Delta)$ belongs to $\mathcal U$.
\end{enumerate}
\end{theorem}

We will use the path identification argument with a different
family of arrays. An ordinary square of $A$ already has the
mixed pairs $x_a y_b$ for $a,b\in E(M)$, where $X,Y$ denote
the copies over two vertices of the triangle. These pairs give
a tensor square of $M$. Merely representing that mixed part
over a division ring would leave two possibly different
representations of $M$. We retain additional pairs to identify
the two matrices away from one row. This omission permits
a path of independent copies of the retained part. We can
eliminate the remaining row by commutative linear algebra.

We use subscripts $x_a,y_a,z_a$ for the three copies in $A$.
For a nonloop $a$ the three labels $x_a,y_a,z_a$ form a
triangle. The restrictions on $X,Y,Z$ are copies of $M$.
The union $X\cup Y$ is a direct sum of the respective copies,
since its rank is $2r(M)$ by the box formula. In particular
$x_I\cup y_I$ is a basis for every basis $I$ of $M$.
For now suppose $M$ is connected of rank $r\ge3$, so it has
no loops. Fix $i\in I$ and write $J=I\setminus\{i\}$.

\subsection{The part of the square to retain}

Let $Q_2$ be any ordinary square of $A$. Define $L$ to be
the restriction of $Q_2$ to the following labels:
\begin{align}
 \mathcal H&=\{x_a y_b:a,b\in E(M)\},\label{A2:H}\\
 \mathcal P&=\{x_j x_k:j,k\in J,\ j\ne k\},\label{A2:P}\\
 \mathcal Z&=\{x_j z_k:j,k\in J,\ j\ne k\}.\label{A2:Z}
\end{align}
Here $x_j x_k$ is an unordered pair and occurs just once.
Both orders of the indices occur in $\mathcal Z$.

\begin{lemma}\label{A2:partial}
The restriction to $\mathcal H$ belongs to $\mathcal T(M,M)$.
The matroid $L$ is connected and has basis
\[
       \mathcal B=\{x_a y_b:a,b\in I\}\ \cup\ \mathcal P .
\]
Its rank is $r^2+\binom{r-1}{2}$.
\end{lemma}
\begin{proof}
The two kinds of fibres of $\mathcal H$ are copies of $M$
by multiplication. The indicated mixed basis is a subset of
the monomial basis, so the box formula follows by extending
bases of subsets in each factor. The mixed part is connected,
since one can move between any two labels through two connected
fibres. For $j,k\in J$, $j\ne k$, the triangle on
\[
                    x_j x_k,\quad x_j y_k,\quad x_j z_k
\]
attaches both additional labels to this part. The asserted
basis is independent by the monomial basis property and
spans by these triangles.
\end{proof}

\begin{theorem}[A finite test inside one power]\label{A2:partialgrid}
For $s\ge2$ let $m=8(s^2+2s+4)$ and set
\[
                          d=2+(2r-1)m.
\]
Every ordinary power of $A$ of degree $d$ has a minor in
$\mathcal T(L,G_s)$ for the $L$ coming from its own
degree-two restriction.
\end{theorem}

\begin{proof}
Define the words
\[
       R=\prod_{h\in J} x_h^m y_h^m,\qquad
       T_t=R x_i^t y_i^{m-t}\qquad(0\le t\le m)
\]
and $S_t=R x_i^t y_i^{m-t-1}z_i$ for $0\le t<m$.
For $w\in E(L)$ use $p_t(w)=T_t w$ and
$q_t(w)=S_t w$. These are copies of $L$ in each fixed
position, and the spoke triangles are the products of
$\{x_i,y_i,z_i\}$ by a common word.

For a basis word $w\in\mathcal B$, its profile records the
number of its two letters at each index of $I$, ignoring the
choice of $x$ or $y$. Different profiles give disjoint
word-basis labels throughout the construction. Within one
profile we must separate the different choices of $x,y$.
For every $w$ we shall give an array of independent monomial
basis labels
\begin{equation}\label{A2:rect}
   P_{t,u}(w)=T_t w\,(x_h/y_h)^{\epsilon u},
             \qquad 0\le t,u\le m,
\end{equation}
with $h\in J$ and $\epsilon=1$ or $-1$. Division abbreviates
removal of factors already present in $R$. At $u=0$ these
labels are the desired spokes.

We check that the arrays can be chosen disjoint. The choice
of $h$ is common to the words of a fixed profile.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A profile concentrated at one index has just the word
$x_a y_a$. Use any $h\in J$, with $\epsilon=1$.
\item A profile at $i$ and $j\in J$ has the two words
$x_i y_j,x_j y_i$. Choose $h\in J\setminus\{j\}$, available
since $r\ge3$, with $\epsilon=1$ in both arrays. The
$x_j$-exponent distinguishes them.
\item For two distinct indices $j,k\in J$ the three words are
$x_j y_k,x_k y_j,x_j x_k$. Use $h=j$ and direct the
$x_j$-words toward increasing $x_j$-exponent and the
$y_j$-word toward decreasing $x_j$-exponent. The first two
kinds of exponents belong respectively to $[m+1,2m+1]$
and $[0,m]$. The two words with $x_j$ differ in the
$x_k$-exponent.
\end{enumerate}
Within any one array the two indices $t,u$ can be read from
the $x_i,x_h$ exponents. Thus all the labels
\eqref{A2:rect} are distinct monomials on the single basis
$x_I\cup y_I$. In particular the spoke copies of $L$ are
a direct sum. The check in (c) allows rank three, where
$J$ itself can be $\{j,k\}$.

The first directions of these rectangles use the triangle
at $i$, with $q_t(w)$ exactly the boundary edges. The
second directions use the triangle at $h$. For each step
use the letter $z_i$ or $z_h$ at the corresponding position,
leaving all other letters fixed. The product with both these
letters supplies the cell point. Lemma~\ref{A2:array} gives
the graphic restrictions, which are jointly skew because
their spoke sets together are independent.

Use the horizontal-boundary layout from
Theorem~\ref{A2:main} on these rectangles with coordinates
$t,u$. Its proof required only the indicated spacing, the
cell rule, the skewness of arrays and the path conditions
(a)--(c) of Lemma~\ref{A2:fold}. These all hold here.
After the crossing and tree contractions, apply the same
graph minor operations. This gives the asserted product.
\end{proof}

\begin{corollary}\label{A2:Lskew}
If $A$ belongs to $\mathcal U$, some $L$ as above is
representable over a division ring. If a square $Q_2$ is
specified in advance and occurs in powers of unbounded
degrees, this holds for its own $L$.
\end{corollary}
\begin{proof}
There are finitely many labelled choices of the square.
One choice occurs in powers of unbounded degrees, and one
may truncate to each degree required in
Theorem~\ref{A2:partialgrid}. The assertion follows by
Lemma~\ref{A2:partial} and S05, Theorem A(i).
\end{proof}

\subsection{Forcing agreement away from one row}

We next use the two orders of the labels in \eqref{A2:Z}.
All division-ring representations act on the right and all
multipliers of columns in a linear combination are on the right.
The commutation statement we need is the commuting-coefficients
lemma in the represented-products argument of S05. We recall
its proof with the normalization used here.

\begin{lemma}[Two matrices]\label{A2:twoM}
In a representation of the mixed part $\mathcal H$ over a
division ring $D$ one can choose representatives $v_{ab}$ of
the mixed labels and two coefficient matrices $U,V$ of $M$
in basis $I$ such that
\begin{equation}\label{A2:kron}
             v_{ab}=\sum_{j,k\in I} v_{jk}U_{ja}V_{kb}.
\end{equation}
Every entry of $U$ commutes with every entry of $V$. Given any
spanning tree of the fundamental bipartite graph of $M$ in
basis $I$, one may set all its entries in both matrices equal
to one.
\end{lemma}
\begin{proof}
Write
\[
       v_{ab}=\sum_{j\in I}v_{jb}U^b_{ja}
             =\sum_{k\in I}v_{ak}V^a_{kb}.
\]
In each case the support is given by the fundamental circuits
of $M$ in basis $I$. The bipartite graph joins a nonbasis
label to the indices in its fundamental circuit. It is
connected since a partition into components would split
the basis and the spans of the components into a direct sum.
Comparing the two expansions in the product basis gives
\[
                      V^j_{kb}U^b_{ja}=U^k_{ja}V^a_{kb}.
\]
In one fixed fibre $b_0$, scale its columns along the chosen
tree to put ones in that tree. At an edge $kb$ of the
tree in the second factor suppose the $b$-fibre has
already been fixed. Replace each $v_{ak}$ by
$v_{ak}V^a_{kb}$ to put ones on that edge in every vertical
fibre. When $k$ was fixed first, replace $v_{ab}$ by
$v_{ab}(V^a_{kb})^{-1}$ instead. The displayed equation
then gives equality of the two horizontal matrices. Propagate
along the tree to obtain one common $U$. The same equation on
the first tree, whose entries are all one, gives a common $V$.
It now states the required elementwise commutation everywhere,
and the product expansion gives \eqref{A2:kron}.
\end{proof}

We need a quotient only on the small retained set. The
information from the original ordinary square is that the
two strips will coincide there, even on labels outside the
chosen basis.

\begin{lemma}[Strip identification]\label{A2:strip}
For $k\in J$, contract in $L$ the labels
\[
       F=\{x_i y_b,\ x_b y_i:b\in I\}
                      \ \cup\ \mathcal Z .
\]
The labels $x_j y_k$ for $j\in J$ remain independent, and
$x_a y_k,x_k y_a$ become parallel nonloops whenever
$a$ is a nonloop in $M/i$.
\end{lemma}
\begin{proof}
Work first in the full square $Q_2$ from which $L$ was
obtained. Let $C=\{x_i,y_i\}\cup\{z_j:j\in J\}$. In $A/C$
the $X$-copy gives $M/i$ and each $y_a$ is parallel to $x_a$
or both are loops. Indeed the pair $x_i,y_i$ spans $z_i$.
Contracting $z_I$ is equivalent on $X,Y$ to contracting the
whole $Z$-copy since $I$ spans. The two copies then agree
point by point by the vertical triangles. The $X$-copy keeps
its rank by the box formula on $X,Z$. Further contraction
of $x_i$ now gives $M/i$.

Contracting all words meeting $C$ in $Q_2$ gives a square of
$A/C$ on the remaining letters. This is the ordinary-power
minor lemma of S05. For a single contracted letter $u$ the
argument is to choose a basis containing $u$ and any letter
$v$ independent of $u$. The two rows are spanned by their
respective word-basis parts, with common basis word $uv$.
Hence on the $v$-row the contraction of the $u$-row does
exactly what contraction of $uv$ does. Dependent letters
become loops as required. Iteration gives the assertion.
In this large quotient the $J$-strip in the statement is
independent, by the word basis, and the required parallelisms
hold by replacement of the two pairs of parallel letters.

In the smaller contraction by $F$ all the basis labels
$x_j y_k,x_k y_j$ with $j\in J$ already agree up to
parallelism, via $x_jx_k$ and the two orders of the linking
labels for $j\ne k$. The $i$ terms have been killed. Hence
both entire strips, including the nonbasis occurrences,
are spanned by $\{x_j y_k:j\in J\}$. This set has full rank
even in the larger contraction, since $F$ is contained
among the words meeting $C$. The additional contraction
therefore preserves every rank on these two strips.
Restriction to $L$ before contracting $F$ does not change
these ranks. This proves the claim.
\end{proof}

\begin{lemma}[One row left]\label{A2:onerow}
If $L$ has a representation over a division ring $D$, then
$M$ has a representation in which the entries off row $i$
belong to a commutative subfield $K$ of $D$. In that
representation all entries in row $i$ commute with $K$.
\end{lemma}
\begin{proof}
Remove the basis vertex $i$ from the fundamental bipartite
graph. Choose a spanning tree of every remaining component,
including the empty edge set for an isolated vertex.
Together these form a forest which extends to a spanning
tree of the original connected graph. Use this same tree in
both factors in Lemma~\ref{A2:twoM}.

For a component with a basis index, choose such an index
$k\in J$ in it and perform the quotient of the representation
of $L$ by $F$ from Lemma~\ref{A2:strip}. Use bars for the
quotient images. For every $a$ in this component the strip
lemma gives a nonzero right scalar $s_a$ with
\[
                         \bar v_{ka}=\bar v_{ak}s_a,
                          \qquad s_k=1.
\]
In fact a nonbasis vertex isolated upon removal of $i$ would
be a loop of $M/i$, and cannot belong to this component.
In basis positions $j$ of the component we have
$\bar v_{kj}=\bar v_{jk}s_j$. Using \eqref{A2:kron}
in the independent strip gives
\[
                         U_{ja}s_a=s_j V_{ja}.
\]
Entries outside the component are zero in the surviving
rows. On each chosen tree edge the two matrix entries
are one, so $s_a=s_j$. Starting at $k$ gives one on all
vertices of the component. We may repeat this comparison
with a different $k$ in each component, without changing
the normalized matrices. Isolated nonbasis vertices have
zero entries in every row of $J$ in both matrices.
Thus
\[
                         U_{ja}=V_{ja}
                         \qquad(j\in J,\ a\in E(M)).
\]
By cross-commutation the common entries commute with each
other and with row $i$ of $U$. Their generated division
subring $K$ is a commutative field and still commutes
with that entire row. Use $U$ as the stated representation.
\end{proof}

\begin{lemma}[Replacing the last row]\label{A2:replace}
Suppose a finite matroid of rank $r$ is represented over a
division ring by a matrix all of whose entries outside a
single row are in a commutative subfield $K$. It is representable
over a purely transcendental extension of $K$.
\end{lemma}
\begin{proof}
Move the exceptional row to the bottom and call it $w$.
For an $r$-subset of labels let $P$ denote the upper
$(r-1)$ by $r$ matrix. Its rank is the same over $K$ and
over the division ring, by reduction over $K$. If the rank
is below $r-1$ this set can never be a basis. Otherwise
choose a nonzero column $h$ over $K$ generating its right
kernel. The set is a basis precisely when $wh\ne0$ on
the indicated columns.

The entries of $w$ span a finite-dimensional right vector
space over $K$. Write
\[
                      w=\sum_{\ell=1}^t d_\ell w_\ell
\]
where $d_1,\ldots,d_t$ form a basis of that space and the
rows $w_\ell$ have entries in $K$. For each kernel test,
$wh=0$ precisely when $w_\ell h=0$ for all $\ell$. Replace
$w$ by $\sum_\ell t_\ell w_\ell$ for algebraically independent
commuting $t_\ell$ over $K$. The same vanishing tests hold.
Thus all bases are preserved. This argument even permits
the exceptional entries to fail to commute with $K$, since
all kernel tests put the $K$-coefficients on the right.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A2:single} for connected inputs]
If $M$ has rank at least three, apply
Corollary~\ref{A2:Lskew} and Lemmas~\ref{A2:onerow} and
\ref{A2:replace}. Ranks at most two are representable over
any sufficiently large field, using a projective line and
restoring parallel copies and loops. Conversely a field model
of $M$ gives a tensor product with $\Delta$ by the ordinary
matrix tensor product, and that product has ordinary powers
in all degrees by multiplication of linear forms. For this
last assertion any word basis gives the prescribed total rank
and multiplication by a nonzero form is injective.
\end{proof}

\subsection{One characteristic across the components}

Choosing the representations of the components separately could
give different characteristics. To avoid this, retain just one
joint matroid for the graphic test.

\begin{proof}[Completion of Theorem~\ref{A2:single}]
Delete loops and their fibres. One can postpone components of
rank one or two, since they can be realized over any infinite
field. Restrict to the other components, calling them
$M_1,\ldots,M_q$. If $q=0$ there is nothing further to prove.
Let $A_j$ denote the restriction of $A$ to the three copies
of component $j$. The $A_j$ form a direct sum by the box
formula. They are connected because each has connected
copies of $M_j$ linked by the vertical triangles.

For each $j$ choose a basis, a distinguished index and
the corresponding retained restriction $L_j$ in the square
on $A_j$. In degree $2q$ keep the products of one label
from each $L_j$. Call the resulting restriction $L_*$. Its
labels factor uniquely because the component alphabets are
disjoint. Every factor fibre is $L_j$ by multiplication.
The product of their indicated bases is a set of distinct
basis words and spans by successive substitutions. Therefore
$L_*$ is a tensor product of those restrictions, and is
connected by the fibres.

Use the construction of Theorem~\ref{A2:partialgrid} with
all the moving letters in $A_1$ and with $L_*$ in place of
$L$. Its degree is $2q+(2r(M_1)-1)m$. Every basis label in
the remaining components is simply fixed throughout its own
rectangle. Different such labels have disjoint basis-word
arrays, and the separation within the first component is
exactly the earlier calculation. The path argument therefore
gives a product of $L_*$ with $G_s$. By finiteness, one
labelled $L_*$ occurs for unbounded $s$. The graphic test
represents this $L_*$ over one division ring $D$. In particular
every one of its factor restrictions $L_j$ is represented
over $D$.

The preceding two lemmas now represent every $M_j$ over a
field of the characteristic of $D$. To put the models together,
tensor their fields over the prime field and quotient that
nonzero commutative algebra by a maximal ideal. The maps from
the individual fields are unital and hence injective.
Adjoin a transcendental element if necessary to have an
infinite field. Take direct sums of the representations,
restore the postponed components and restore the loops.
The reverse direction was proved over a field without any
connectivity hypothesis.
\end{proof}

\begin{remark}[Quantifiers]
If for every $d$ some product with $\Delta$ has a power of
degree $d$, then a single labelled product recurs for
unbounded degrees. Thus this version of the hypothesis also
suffices. The theorem does not assert that $M\in\mathcal U$
alone gives the required product in $\mathcal U$; indeed,
\cite[Theorems~A and~B]{CuiRank} constructs rank-$\ge 4$ matroids in
$\mathcal U$ with no field representation, showing that the single
auxiliary triangle $\Delta$ is necessary.
\end{remark}

\section*{Finite check}
The supplementary script \texttt{arrays.py} enumerates the basis
rectangles of Theorem~\ref{A2:partialgrid} at ranks three through five
for $s=2,3$. It checks the degree and distinctness of the words.
The path contractions and the general theorem are proved above.

\section*{AI assistance}
OpenAI Codex (GPT-6.3 Astra) assisted with mathematical exploration, proof development, writing, reference searches and finite checks. The contributor is \href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui (ORCID 0009-0000-7935-6525)}. No formal proof assistant was used, and the results have not undergone independent peer review.

\end{document}